\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=1.12in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\kk}{\mathbb K}
\newcommand{\yy}{\mathbf y}
\newcommand{\initial}{\operatorname{in}}
\DeclareMathOperator{\ord}{ord}
\newcommand{\coef}[1]{[#1]}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cS}{\mathcal S}
\newcommand{\cP}{\mathcal P}
\title[Sharp coefficient bounds for Hilbert's series]{Sharp coefficient bounds for Hilbert's series\\ and ordered factorizations}
\hypersetup{pdftitle={Sharp coefficient bounds for Hilbert's series and ordered factorizations},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the ninth paper in the series \emph{Complex Geometry of Integers}.}
\date{}
\begin{document}
\begin{abstract}
Let $c_h(n)$ count ordered factorizations of $n$ into $h$ integers greater
than one. We study polynomial expressions of degree at most $d$ in mixed
derivatives of $\sum_{n\ge2}c_h(n)x^n n^{-s}$. For a class of $r\le6$
derivatives that includes the complete second jet, we prove that the largest
possible first nonzero Dirichlet index is $M^d$, where $M$ is the $r$th
integer with at least $h$ prime factors counted with multiplicity.
We construct $\binom{d+r}{r}$ coefficient positions within this bound
that determine the polynomial. Both the number of positions and their
largest index are minimal. For the second jet of Hilbert's series the
sharp bound is $7^d$. For ordered factorizations into two factors it is
$12^d$. We also prove joint algebraic independence of all mixed derivatives
over all $h$, including after specialization to any fixed $0<|x|<1$.
For any two undifferentiated series at levels $h<k$, we determine
all possible first indices. The same $\binom{d+2}{2}$ positions attain
the sharp cutoff $2^{kd}$ for symbolic $x$ and for every fixed
$0<|x|<1$.
\end{abstract}
\maketitle

\section{Coefficient tests and main results}

Consider Hilbert's series and two commuting differential operators
\[
 L(x,s)=\sum_{n\ge1}x^n n^{-s},\qquad E=x\partial_x,\qquad D=\partial_s.
\]
Hilbert conjectured that $L$ satisfies no algebraic partial differential
equation \cite[p.~468]{Hilbert}. Ostrowski proved this conjecture
\cite[Theorem~2]{Ostrowski}. We determine the shortest initial segment of the Dirichlet
expansion that detects every nonzero polynomial of bounded degree
in certain derivatives of $L$ or of one of its weighted variants.
For example, a quadratic polynomial in the six functions
\[
 L,\quad L_x,\quad L_s,\quad L_{xx},\quad L_{xs},\quad L_{ss}
\]
has $28$ coefficients. We give $28$ Dirichlet indices through $49$ that
recover all of them. A suitable square has first nonzero index $49$.

For $h\ge1$ let $c_h(n)$ count the ordered tuples $(n_1,\ldots,n_h)$
with $n_i\ge2$ and $n_1\cdots n_h=n$. Write $\Omega(n)$ for the number of
prime factors counted with multiplicity, with $\Omega(1)=0$. Thus
\[
 S_h=\{n:c_h(n)>0\}=\{n:\Omega(n)\ge h\},\qquad
 F_h(x,s)=\sum_{n\ge2}c_h(n)x^n n^{-s}.
\]
In particular $F_1=L-x$ and $c_2(n)=\tau(n)-2$ for $n\ge2$, where
$\tau$ is the divisor function. The bound $c_h(n)\le n^h$ gives locally
uniform absolute convergence for $|x|<1$, $s\in\C$, also after any fixed
number of differentiations.

We use the field $\kk=\C(x,s)$, or $\kk=\C(s)$ when all derivatives have
been evaluated at a fixed $0<|x|<1$. For a formal Dirichlet series $Q$
over $\kk$, write $\coef{n}Q$ for the coefficient of $n^{-s}$ and put
\[
 \ord Q=\min\{n:\coef{n}Q\ne0\},\qquad \ord 0=\infty.
\]
In particular $\coef{n}E^aD^bF_h=c_h(n)x^n n^a(-\log n)^b$.
We take coefficients formally, keeping the rational functions in $\kk$
as scalars throughout. Section~\ref{sec:formal} relates this convention
to identities of analytic functions.

A \emph{test} for $U=(U_1,\ldots,U_r)$ in degree $d$ is a finite set
$I$ of positive integers such that
\[
 P\longmapsto \big(\coef{n}P(U)\big)_{n\in I}
 \quad\text{is injective on }\quad
 \cP_{r,d}=\kk[X_1,\ldots,X_r]_{\le d}.
\]
We minimize both $|I|$ and $\max I$. Each observation is one coefficient of
the substituted expression. For the choice of derivatives, let $\cA$ be
a finite set of distinct pairs of nonnegative integers with the property
\begin{equation}\label{eq:closed}
 (a,b)\in\cA\ \Longrightarrow\ (a,j)\in\cA\quad(0\le j\le b).
\end{equation}

\begin{theorem}\label{th:sharp}
Fix $h\ge1$ and let $\cA$ satisfy \eqref{eq:closed} with
$1\le r=|\cA|\le6$. Set
$U=(E^aD^bF_h)_{(a,b)\in\cA}$, and let $M$ be the $r$th element of $S_h$
in increasing order. For every integer $d\ge0$ and either coefficient field,
\begin{equation}\label{eq:sharp}
 \max_{0\ne P\in\cP_{r,d}}\ord P(U)=M^d .
\end{equation}
There is a test with exactly $\binom{d+r}{r}$ positions and largest
index $M^d$. Both quantities are minimal. The constructions below depend
only on $h,r,d$.
\end{theorem}

Every initial segment of
\begin{equation}\label{eq:six}
 F_h,\quad EF_h,\quad DF_h,\quad EDF_h,\quad E^2F_h,\quad D^2F_h
\end{equation}
satisfies \eqref{eq:closed}. The conclusion is invariant under invertible
affine changes over $\kk$, since they act bijectively on $\cP_{r,d}$.
This includes replacing $F_1$ by $L$ in \eqref{eq:six} and passing from
the full list to ordinary partial derivatives.
The first six elements of $S_h$ are as follows, with $m=2^h$.
\begin{equation}\label{eq:support}
\begin{array}{c|rrrrrr}
 r&1&2&3&4&5&6\\ \hline
 h=1&2&3&4&5&6&7\\
 h=2&4&6&8&9&10&12\\
 h\ge2& m&3m/2&2m&9m/4&5m/2&3m
\end{array}
\end{equation}
Indeed, for $h\ge2$ one starts with $h$ copies of $2$.
At most two replacements by larger primes can keep the product at most
$3m$, and only the pair $3,3$ works for two replacements. With $h+1$
prime factors the possibilities are $2m$ and $3m$.

\begin{theorem}\label{th:joint}
The functions $E^aD^bF_h$ for all $h\ge1$ and $a,b\ge0$ are jointly
algebraically independent over $\C(x,s)$. After taking the derivatives
and fixing any $0<|x|<1$, they are jointly algebraically independent over
$\C(s)$.

For the first assertion, take a finite list $U$ of distinct functions,
completing its pairs at each $h$ to satisfy \eqref{eq:closed}. Let $r$ be
the resulting number of functions, $H$ the largest $h$, and $p_r$ the
$r$th prime. For every nonzero polynomial of degree at most $d$ in the
list, one has
\begin{equation}\label{eq:joint}
 \ord P(U)\le (2^{H-1}p_r)^d .
\end{equation}
\end{theorem}

At $x=1$ one has $F_h(1,s)=(\zeta(s)-1)^h$ for $\Re s>1$. The factor
$x^n$ in each coefficient is essential to the joint assertion.

For two levels $h<k$ with no derivatives, Theorem~\ref{th:two}
gives a single optimal test for both coefficient fields. It
identifies every possible first index and gives the sharp cutoff
$2^{kd}$, even when $h$ and $k$ have a common divisor.

\subsection*{Earlier bounds}
Ostrowski's general criterion \cite[Theorem~3]{Ostrowski} also applies
to the individual $F_h$. The polynomial coefficient degrees are $n$
on $S_h$, the exponents $\log n$ satisfy
$\log n/\log\log n\longrightarrow\infty$, and their rational span has
infinite dimension since $2^{h-1}p\in S_h$ for every prime $p$.
The arithmetic function ring of Cashwell and Everett \cite{CE} and
the Jacobian criterion of Shapiro and Sparer \cite{SS} give an algebraic
setting for such independence questions.

Komatsu, Laohakosol and Ruengsinsub \cite[Theorem~3.4]{KLR}
bound the reciprocal of the first nonzero index from below. For a single
$h$ and $r$ columns as in Theorem~\ref{th:sharp}, take the first $r$
primes $p_i$. The first nonzero coefficient on the multiples of $p_i$
is at $2^{h-1}p_i$ for each column. The corresponding matrix is invertible
by Lemma~\ref{lem:eval} below. Thus their bound gives
$\ord P(U)\le (2^{h-1}p_r)^d$. Their complex scalar result applies at
fixed $x$ after clearing denominators and separating powers of $s$.
Specializing $x$ away from the zeros of a nonzero coefficient gives
the symbolic bound as well. For $r=6$ and $h=1,2$ the two bases are
$13,26$, respectively. Theorem~\ref{th:sharp} reduces them to $7,12$.

At composite indices products can have the same first term as a single
column. Pong \cite[pp.~171--172]{Pong} gave a counterexample to the
arbitrary-index criterion in \cite[Theorem~2.2]{KLRII}.
The main issue in \eqref{eq:sharp} is to resolve these coincidences
while keeping all selected indices at most $M^d$. The proof uses
weighted comparisons of integer factorizations to find independent
rows, followed by separate estimates of the actual integers.

\section{Formal coefficients and interpolation}\label{sec:formal}

Associate to $n$ the monomial $\yy(n)=\prod_p y_p^{v_p(n)}$ in variables
indexed by primes. We identify $Q$ with $\sum_n\coef{n}Q\,\yy(n)$.
Multiplication gives Dirichlet convolution, a finite sum at each $n$.
Since the smallest index of a product comes from the two smallest
indices, $\ord(QR)=(\ord Q)(\ord R)$ for nonzero series.

For the series considered here a formal relation is equivalent to an
analytic identity. To see the nontrivial direction, clear denominators.
If a first nonzero coefficient occurs at $n_0$, specialize $x$ if necessary
so that this coefficient remains a nonzero polynomial in $s$.
The coefficients in $s$ have bounded degree and the sums of the absolute
values of their scalar coefficients over the indices converge, by the
absolute convergence of the input series and finite convolution.
After multiplication by $n_0^s$, the tail for real $s\to+\infty$ is
$O((1+s)^B(n_0/(n_0+1))^s)$ for some $B$. This cannot cancel the
polynomial at $n_0$.

\begin{lemma}\label{lem:eval}
Any $r$ distinct rows in $S_h$ give an invertible coefficient matrix for
the $r$ columns indexed by \eqref{eq:closed}, with no restriction on $r$.
After normalizing any $r$ rows to the identity, every square minor on
additional rows is nonzero.
\end{lemma}
\begin{proof}
Remove the nonzero factors $c_h(n)x^n$ from the rows. A dependence
would give a nonzero exponential polynomial
$\sum_a e^{at}P_a(t)$ vanishing at $r$ distinct real points $t=\log n$,
with $\deg P_a\le B_a=\max\{b:(a,b)\in\cA\}$. The matrix is real, so
we may take real coefficients. Divide by the exponential with least
active exponent $a_0$ and differentiate $B_{a_0}+1$ times. This removes
that polynomial and preserves the degrees of all remaining nonzero
polynomials. Rolle's theorem and induction, starting with a single
polynomial, bound the number of distinct zeros by
$\sum_a(B_a+1)-1=r-1$. For the assertion on minors, replace the
corresponding identity rows by the additional rows and expand along
the unchanged identity rows.
\end{proof}

Normalize the first $r$ rows in $S_h$ to the identity and let $G_j$
denote the resulting column at index $j$. Then $\ord G_j=j$.
The power $G_M^d$ gives the lower bound in \eqref{eq:sharp}, and
dimension gives the lower bound $\binom{d+r}{r}$ on the number of
positions. It remains to exhibit that many rows with an invertible
matrix.

We will assign positive multiplicative weights greater than one to primes,
or additive vector weights ordered lexicographically. The choices have
only finitely many integers below any given weight. Write $\initial Q$
for the sum of all terms of least weight in $Q$. In particular
$\initial(QR)=\initial Q\,\initial R$, since polynomials in the $y_p$
form a domain. We will construct $\binom{d+r}{r}$ polynomial expressions
of degree at most $d$ and select rows among the monomials of their initial
forms. If at each weight the selected rows give an invertible matrix on
the initial forms of that weight, the full matrix is block triangular
with invertible diagonal blocks. This proves both that the expressions
form a basis and that the rows give a test.

\begin{lemma}\label{lem:binary}
Let $R,S$ be independent binary linear forms, both nonzero at $(1,0)$.
For distinct $k_1,\ldots,k_l\in\{0,\ldots,t\}$, the coefficient matrix of
$R^{k_i}S^{t-k_i}$ on the monomials $Y^{t-j}Z^j$, $0\le j<l$, is invertible.
\end{lemma}
\begin{proof}
Set $Y=1$, divide by the unit $S(1,Z)^t$ and write
$\phi(Z)=R(1,Z)/S(1,Z)$. The parameter $\phi(Z)/\phi(0)-1$ has nonzero
linear coefficient. Both operations are invertible modulo $Z^l$. Up to
column scaling the matrix in the new parameter is
$\big(\binom{k_i}{j}\big)_{j,i}$, invertible by polynomial interpolation.
\end{proof}

\section{Tests for the first factorization count}\label{sec:first}

For $r=1,2$ the proof works at every $h$. Products of the first two
indices $m$ and $3m/2$ determine their exponents uniquely by the valuations
at $3$ and $2$. Take the ordinary initial indices of all monomials of
degree at most $d$ in the available columns. They are distinct and at most
$M^d$.

Now let $h=1$. Denote the normalized columns $G_2,\allowbreak G_3,\allowbreak G_4,\allowbreak G_5,\allowbreak G_6,\allowbreak G_7$ by
$A,C,J,T,L_0,V$ in that order, using only the first $r$.

\subsection{Three and four columns}
For $r=3$ put $Z=A^2-J$. Then $\ord Z=5$ by Lemma~\ref{lem:eval}, since
the square has zero coefficient at a prime. For $r=4$ put
\[
 H_0=A^2-J,\qquad Z=H_0-(\coef{6}H_0)AC .
\]
The coefficient at $5$ is now zero by normalization. The term at $6$
has been removed, and $\coef{7}Z=-\coef{7}J\ne0$. Thus $\ord Z=7$.
For either value of $r$ use the polynomials
\[
 A^\epsilon C^bJ^cT^e Z^u,\qquad
 \epsilon\in\{0,1\},\qquad \epsilon+b+c+e+2u\le d,
\]
where $e=0$ for $r=3$. Here and below unspecified exponents are
nonnegative integers. Writing the old exponent of $A$ as $\epsilon+2u$
gives the required count. Take as rows the indices
$2^\epsilon3^b4^c5^e(\ord Z)^u$. They are distinct by unique factorization
and at most $M^d$ since $\ord Z\le M^2$.

\subsection{Five and six columns}
Put $(p,q)=(7,11)$ for $r=5$ and $(p,q)=(11,13)$ for $r=6$.
Assign both primes multiplicative weight $15/2$, keeping weight $\ell$
for every other prime $\ell$. The first $r$ terms are still at
$2,\ldots,M=r+1$, and the next weight is attained just at $p,q$.
For
\[
 Z=J-A^2,\qquad W=L_0-AC
\]
the initial forms $R=\initial Z$, $S=\initial W$ are independent linear
forms in $y_p,y_q$ with nonzero $y_p$ coefficients. Indeed the two
products have all terms after their leading terms of weight greater
than $15/2$, and the required minors are nonzero by Lemma~\ref{lem:eval}.

Group the monomials $A^a C^b J^c T^e L_0^f V^g$ of degree at most $d$
by the integer
\[
 n=2^i3^j5^e7^g,\qquad i=a+2c+f,\quad j=b+f ,
\]
with $g=0$ for $r=5$. Within a group the pair $(c,f)$ determines the
monomial. Expanding $J=A^2+Z$ and $L_0=AC+W$ gives the terms
\[
 \binom{c}{u}\binom{f}{v}
 A^{i-2u-v}C^{j-v}T^e V^g Z^u W^v ,
 \qquad 0\le u\le c,\quad 0\le v\le f .
\]
For each pair $(u,v)$ occurring in the group, form the numerical row
\[
 \left(\binom{c}{u}\binom{f}{v}\right)_{(c,f)} .
\]
Order these rows by increasing
$\rho(u,v)=(15/8)^u(5/4)^v$, the ratio of the new weight to $n$.
The ratios are distinct by their valuations at $3$ and $5$.
Keep each row that increases rank. The rows have full column rank by
binomial interpolation on a rectangle containing the finite set of pairs.

For every retained row choose a combination of the original monomials
annihilated by the preceding rows and taking value $1$ on this row.
Such a combination exists by the row span criterion. Its initial form is
\begin{equation}\label{eq:initialone}
 \yy(B)R^u S^v,\qquad B=\frac{n}{4^u6^v},\qquad t=u+v .
\end{equation}
Indeed the coefficients of all terms of smaller ratio vanish identically
in the expansion. Group the resulting expressions by $(B,t)$.
The exponents $u$ within each group are distinct since $B,t,u$ recover
$v,n$. With $l$ expressions in the group, take the rows
\begin{equation}\label{eq:rowsone}
 Bp^{t-j'}q^{j'},\qquad 0\le j'<l .
\end{equation}
Lemma~\ref{lem:binary} gives invertibility. Even at the same weight,
different pairs $(B,t)$ have disjoint initial supports since $(B,pq)=1$.
This proves the required rank.

\subsection{The bound on the actual indices}
Fix any retained row $(u,v)$ and a combination as above with coefficients
$\lambda_{c,f}$. Among the nonzero coefficients choose the largest $b$,
then the largest $a$ for that $b$. Write these as $b_*,a_*=2l_0+\epsilon$,
where $\epsilon\in\{0,1\}$. The polynomial in $c,f$
\[
 \binom{(i-2c-f-\epsilon)/2}{l_0}\binom{j-f}{b_*}
\]
equals one at the chosen point and zero elsewhere on this support.
The second factor fixes $b=b_*$, hence $f$. The remaining values of $a$
then have the same parity. In the product binomial basis this polynomial
uses only rows $(u',v')$ with $u'\le l_0$ and $u'+v'\le l_0+b_*$, by its
degree in $c$ and its total degree. At least one such row is nonzero on
$\lambda$. By minimality of the first nonzero ratio,
\[
 (5/4)^{2u+v}\le \rho(u,v)\le(15/8)^{l_0}(5/4)^{b_*}
 \le(5/4)^{3l_0+b_*}.
\]
Thus $2u+v\le3l_0+b_*$. For both $(M,q)=(6,11),(7,13)$ one has
\[
 q/4\le(q/6)^2,\qquad (q/6)^3\le(M/2)^2,\qquad q/6\le M/3.
\]
Consequently every index in \eqref{eq:rowsone} is bounded by
\[
 Bq^t=n(q/4)^u(q/6)^v
 \le n(M/2)^{a_*}(M/3)^{b_*}\le M^d .
\]
The last inequality replaces the factors $2$ and $3$ of the chosen
monomial belonging to $A,C$ by $M$. All its other factors are at most $M$.

\section{Three to five columns for higher factorization counts}
\label{sec:higher}

Let $h\ge2$ and $m=2^h$. Define the six integers
\[
 (a_0,c_0,j_0,k_0,t_0,l_0)=(m,3m/2,2m,9m/4,5m/2,3m).
\]
Use $A,C,J,K,T,L_0$ for the corresponding normalized columns, again
retaining only those in use. The basic equalities between indices are
$c_0^2=a_0 k_0$ and $a_0^{h+1}=j_0^h$.

\subsection{Three columns}
Give the prime $3$ multiplicative weight $10/3$ and leave the other
weights unchanged. The first three indices in $S_h$ are still
$a_0,c_0,j_0$, followed by $5m/2$. Indeed two replacements of $2$
by $3$ cost a relative factor $25/9>5/2$. Set
\[
 W=A^{h+1}-J^h.
\]
The smallest relative increase comes from replacing one $J$ by its term
at $5m/2$, whose coefficient is nonzero by Lemma~\ref{lem:eval}.
Thus $\initial W$ is a nonzero multiple of
$y_2^{h(h+1)-2}y_5$. Use
\[
 A^a C^b J^c W^v,\qquad 0\le a\le h,\qquad a+b+c+(h+1)v\le d .
\]
The count follows by division of the old $A$ exponent by $h+1$.
Read the indices of their initial monomials. The valuations at $5,3$
recover $v,b$, and the valuation at $2$ then determines $a$ modulo
$h+1$ and hence $a,c$. The initial index of $W$ is
$(5/4)m^{h+1}\le j_0^{h+1}$, giving the required bound.

\subsection{Four and five columns}
For $r=4$ give $p=5,q=7$ weight $5$. For $r=5$ give $p=7,q=11$
weight $11/2$. Keep all remaining weights unchanged. In both cases
the initial indices of the columns are unchanged, and the next group
in $S_h$ consists of $mp/2,mq/2$. This follows by considering
replacements of $2$ among $h$ factors and the possibility of one
extra factor $2$. For each column $G$ put
\[
 R_G=(\coef{mp/2}G)y_p+(\coef{mq/2}G)y_q .
\]
The forms $R_K,R_J$ satisfy Lemma~\ref{lem:binary} by
Lemma~\ref{lem:eval}. With $W$ as before and $Z=C^2-AK$ one has
\[
 \initial Z=-y_2^{2h-1}R_K,\qquad
 \initial W=-h y_2^{h(h+1)-2}R_J .
\]
In each difference the leading monomials cancel and the largest
initial index among the factors yields the smallest relative increase.

Use the expressions
\[
 A^a C^b J^c K^e T^f Z^u W^v,\qquad
 a\le h,\quad b\le1,\quad a+b+c+e+f+2u+(h+1)v\le d ,
\]
with $f=0$ if $r=4$. Recovering the old exponents
$a+(h+1)v$ and $b+2u$ gives exactly the desired count.
Up to nonzero scalars the initial forms are
$\yy(B) R_K^uR_J^v$, where $B=2^I3^{b+2e}5^f$ and
\[
 I=ha+(h-1)b+(h+1)c+(h-2)e+(h-1)f+(2h-1)u+
 \big(h(h+1)-2\big)v .
\]
Group them by $(B,t)$, $t=u+v$. Within a group, $u$ determines $v$.
The exponent of $3$ determines $b,e$, that of $5$ gives $f$, and
reduction of $I$ modulo $h+1$ then determines $a$, leaving $c$ fixed.
Thus for a group of size $l$ the indices $Bp^{t-j}q^j$, $0\le j<l$,
work by Lemma~\ref{lem:binary}. Again the initial supports of different
groups are disjoint. The largest actual indices in $\initial Z,\initial W$
are $(q/2)m^2$ and $(q/4)m^{h+1}$, at most $M^2$ and $M^{h+1}$
respectively for the two choices of $(M,q)$. This proves the bound.

\section{Six columns for higher factorization counts}\label{sec:six}

Keep the notation of Section~\ref{sec:higher} and take $M=l_0=3m$.
We first separate monomials within each group having the same product
of initial indices. The resulting initial forms involve three further
primes. We then select specific coefficients of these forms to control
the largest index.

\subsection{Weights and leading terms}
Use additive weights in lexicographic order, extended from primes by
$\wt(n)=\sum_\ell v_\ell(n)\wt(\ell)$ with the following prime weights.
\[
\begin{array}{c|ccccc}
 \ell&2&3&5&7,11,13&\ell>13\\ \hline
 \wt(\ell)&(1,1,0)&(2,1,0)&(5/2,1,0)&(3,2,1)&(\ell,0,0)
\end{array}
\]
Relative to $\wt(m)$ the six indices $a_0,c_0,j_0,k_0,t_0,l_0$
have respective weights
\[
 (0,0,0),\quad(1,0,0),\quad(1,1,0),\quad(2,0,0),\quad
 (3/2,0,0),\quad(2,1,0).
\]
These are the same six indices as before, although $t_0$ now
precedes $k_0$ in weight. Normalization on this set therefore still
applies. The next group has relative weight $(2,1,1)$ and consists exactly
of $mp/2$ for $p=7,11,13$. Indeed, among $h$ prime factors at most two
replacements of $2$ can have first weight increment at most $2$.
With $h+1$ factors only the all-$2$ choice and a single replacement
by $3$ qualify. With $h+2$ factors the smallest increment is $(2,2,0)$.

For a normalized column $G$ of initial index $g_0$ set
\[
 R_G=\sum_{p=7,11,13}(\coef{mp/2}G)y_p,\qquad
 \Delta_G=G/\yy(g_0)-1.
\]
Here monomial division is allowed temporarily. Every calculation involves
only finitely many such divisions and can be cleared by a single monomial.
By normalization,
$\initial\Delta_G=y_2^{h-1}R_G/\yy(g_0)$.
In particular the weights of $\Delta_J,\Delta_K,\Delta_{L_0}$ are
\begin{equation}\label{eq:increments}
 (1,0,1),\qquad(0,1,1),\qquad(0,0,1)
\end{equation}
respectively, where the weight of a series means its least weight.
The weights of $\Delta_A,\Delta_C$ exceed all three.
All minors of the coefficient matrix of $R_J,R_K,R_{L_0}$ are nonzero
by Lemma~\ref{lem:eval}.

Group the monomials $A^aC^bJ^cK^eT^fL_0^g$ of degree
$N=a+b+c+e+f+g\le d$ by their initial integer
\[
 n=a_0^a c_0^b j_0^c k_0^e t_0^f l_0^g.
\]
Let $\cS_n$ be the set of triples $(c,e,g)$ occurring in this group.
The other exponents are determined by
\begin{equation}\label{eq:recover}
 f=v_5(n),\qquad b=v_3(n)-2e-g,\qquad
 N=(\Omega(n)-c-g)/h,\qquad a=N-b-c-e-f-g .
\end{equation}
In particular $a,b$ are affine functions of the triple.
For a nonzero combination with coefficients $\lambda_{ceg}$ define
\[
 \mu_{uvw}=\sum_{(c,e,g)\in\cS_n}
 \lambda_{ceg}\binom cu\binom ev\binom gw .
\]
The binomial polynomials span all functions on this finite set, so some
moment is nonzero.

\begin{lemma}\label{lem:moment}
Let $(u,v,w)$ be the lexicographically first triple with
$\mu_{uvw}\ne0$. The initial form of the combination is
\begin{equation}\label{eq:initialsix}
 \mu_{uvw}\,\yy(B) R_J^u R_K^v R_{L_0}^w,\qquad
 t=u+v+w,\qquad B=\frac{n(m/2)^t}{j_0^u k_0^v l_0^w}.
\end{equation}
Here $B$ is an integer with prime factors among $2,3,5$.
\end{lemma}
\begin{proof}
Remove $\yy(n)$ and the common unit $(1+\Delta_T)^f$.
In the remaining binomial expansion the coefficient of
$\Delta_J^{u'}\Delta_K^{v'}\Delta_{L_0}^{w'}$ with no other factors
is $\mu_{u'v'w'}$. Its weight is
$(u',v',u'+v'+w')$, by \eqref{eq:increments}. This gives exactly the
lexicographic order of the moments.

A term using also $\Delta_A^i\Delta_C^j$, $i+j>0$, has the additional
factor $\binom ai\binom bj$ inside the sum. This is a polynomial in
$c,e,g$ of degree at most $i+j$. By repeatedly using
\[
 x\binom{x}{k}=k\binom{x}{k}+(k+1)\binom{x}{k+1},
\]
its coefficient is a linear combination of pure moments with the three
orders increased by nonnegative amounts of sum at most $i+j$.
Each such moment has weight strictly smaller than the term under
consideration, since each added increment in \eqref{eq:increments}
costs less than either $\Delta_A$ or $\Delta_C$. Thus any nonzero
coefficient of this kind occurs after a nonzero pure moment.
This proves \eqref{eq:initialsix}. Some summand of $\mu_{uvw}$ has
$c\ge u,e\ge v,g\ge w$, which proves the assertion about $B$.
\end{proof}

\subsection{Indices of the first nonzero moments}
For fixed $n$ set
\[
 n_{eg}=\#\{c:(c,e,g)\in\cS_n\},\qquad
 N_g(u)=\#\{e:n_{eg}>u\},\qquad
 H(u,v)=\#\{g:N_g(u)>v\}.
\]
Call $(u,v,w)$ admissible at $n$ if $w<H(u,v)$.

\begin{lemma}\label{lem:count}
The triples that occur as the first nonzero moment of a combination
are precisely the admissible triples. We may choose a basis of combinations
with one initial form \eqref{eq:initialsix} for each admissible triple.
\end{lemma}
\begin{proof}
For each $u'<u$ all moments with this first index vanish.
Interpolation in $e,g$ gives
$\sum_c\lambda_{ceg}\binom c{u'}=0$ for every fixed pair $(e,g)$.
Thus a nonzero $u$th sum at a pair requires $n_{eg}>u$, by
the invertibility of the first $n_{eg}$ binomial rows on distinct
values of $c$. At order $u$, every $e$-moment of order below $v$
vanishes for each fixed $g$, by interpolation in $g$. A nonzero
$(u,v)$ sum at $g$ therefore requires $N_g(u)>v$. Finally, cancellation
of the first $w$ moments in $g$ requires more than $w$ such values of $g$
if the next moment is nonzero.

Order the binomial rows lexicographically, discarding zero rows. Only
finitely many remain. A row can be first nonzero on a combination exactly
when it increases the row rank. The final rank is $|\cS_n|$ by interpolation.
All rank increases must occur at admissible triples, and their number is
accounted for by
\[
 \sum_{u,v\ge0} H(u,v)=\sum_{u,g\ge0} N_g(u)
 =\sum_{e,g\ge0}n_{eg}=|\cS_n|.
\]
Each admissible row is therefore a rank increase. The combinations
which first take value one at these successive rows are independent
by triangularity.
\end{proof}

\subsection{A size estimate}
For every admissible triple at $n$ we claim
\begin{equation}\label{eq:bound}
 \frac{M^d}{n}\ \ge\
 (13/4)^u(26/9)^v(7/6)^w .
\end{equation}
Choose the smallest and largest qualifying $g$, denoted by $g_-,g_+$,
so $g_+-g_-\ge w$. For each endpoint choose the smallest qualifying
$e$ and then the smallest available $c$. Denote the resulting exponents
by subscripts $-$ and $+$. At both endpoints $b\ge2v$ by
\eqref{eq:recover}, since at least $v$ larger $e$ values are available.
At fixed $e,g$, distinct $c$ values differ by multiples of $h$.
Increasing $c$ by $h$ decreases $a$ by $h+1$. Hence $a\ge(h+1)u$
at both endpoints.

For either choice,
\[
 \frac{M^d}{n}=
 M^{d-N}3^a2^b(3/2)^c(4/3)^e(6/5)^f .
\]
If $c_-\ge w/2$, use $(3/2)^{c_-}\ge(7/6)^w$.
Otherwise
\[
 N_- - N_+ = (c_+-c_-+g_+-g_-)/h \ge w/(2h).
\]
Use the upper endpoint and $M^{d-N_+}\ge M^{w/(2h)}\ge(7/6)^w$.
In both cases we obtain $3^{(h+1)u}4^v(7/6)^w$, which implies
\eqref{eq:bound}.

\subsection{Regrouping the initial forms}
Group the basis in Lemma~\ref{lem:count} over all $n$ by $(B,t)$
in \eqref{eq:initialsix}. Within each group the pairs $(u,v)$ are
distinct, since together with $B,t$ they determine $w,n$. Denote the
set of such pairs by $\cS$.

\begin{lemma}\label{lem:lower}
If $(u,v)\in\cS$, then decreasing either positive coordinate by one
gives another pair in $\cS$.
\end{lemma}
\begin{proof}
For $u>0$ change $n$ to $nl_0/j_0$ and the triple to
$(u-1,v,w+1)$. For every qualifying $g$ and each of its qualifying
$e$, at least $u$ distinct values $c\ge1$ are available.
Replacing one $J$ by $L_0$ gives that many distinct $c-1$ at $(e,g+1)$.
An extra value of the last coordinate is needed. At the original
smallest qualifying $g$ and each qualifying $e$, discard the largest
$c$. Each remaining choice has $a\ge h+1$. Replace one $A$ by $C$.
The multiplier is again $c_0/a_0=l_0/j_0=3/2$, and $g$ stays fixed.
This supplies the extra value.

For $v>0$ use $nl_0/k_0$ and $(u,v-1,w+1)$. For each qualifying $g$
at least $v$ qualifying $e$ are positive. Replacing one $K$ by $L_0$
gives the required groups at $g+1$. At the original smallest qualifying
$g$ discard the largest qualifying $e$. Each remaining group has
$b\ge2$. Replace one $C$ by $J$, with the same multiplier
$j_0/c_0=l_0/k_0=4/3$. Distinct $c$ remain distinct and $g$ stays fixed.
All these replacements preserve total degree and the indicated $(B,t)$.
\end{proof}

For each group let $r_j=\#\{(u,v)\in\cS:u+v=j\}$. Take the rows
\begin{equation}\label{eq:rows}
 B\,7^{t-j}11^{j-k}13^k,\qquad 0\le j\le t,\qquad 0\le k<r_j .
\end{equation}
The number of rows in the group is $|\cS|$, since $r_j\le j+1$.
For a pair with $u+v=j$, \eqref{eq:bound} gives
\[
 B\,7^{t-j}13^j
 =n(13/4)^u(26/9)^v(7/6)^w\le M^d .
\]
Different pairs $(B,t)$ give disjoint initial supports even if their
weights agree. Indeed the part of the index supported on $2,3,5$
is $B$ and the degree in the three new primes is $t$.

To prove invertibility in one group, remove $\yy(B)$, set
$y_7=1,y_{11}=z,y_{13}=z'$ and put $P=R_J/R_{L_0}$, $Q=R_K/R_{L_0}$.
These are regular at the origin. After scaling the columns, the initial
forms become $R_{L_0}^t P^u Q^v$. By Lemma~\ref{lem:lower} we can
replace $P,Q$ by $P-P(0),Q-Q(0)$ by an invertible triangular column
operation. The two linear parts are independent by the nonzero
three-by-three determinant of the forms $R_G$. Each has nonzero
$z$ coefficient by the two-by-two minors. The lowest degree of the
resulting column is $j=u+v$ and its homogeneous part of that degree
is the corresponding product of linear parts times $R_{L_0}(0)^t$.
The rows \eqref{eq:rows} read the monomials $z^{j-k}(z')^k$ with
$0\le k<r_j$. Each diagonal block in order of $j$ is invertible by
Lemma~\ref{lem:binary}. Together with the triangularity by weight this
proves Theorem~\ref{th:sharp}.

\begin{example}[Quadratic tests for six derivatives]\label{ex:quadratic}
For $r=6,d=2$ one needs $1+6+21=28$ positions.
At $h=1$, formula \eqref{eq:rowsone} gives
\[
\begin{array}{rrrrrrrrrrrrrr}
1&2&3&4&5&6&7&8&9&10&11&12&13&14\\
15&16&18&20&21&22&24&25&28&30&35&36&42&49 .
\end{array}
\]
For instance the two products with initial index $12$ are $AL_0$ and
$CJ$. Their difference has initial form $y_2 S$, where $S=\initial W$
in Section~\ref{sec:first}. This supplies the row at $22$.
At $h=2$, formula \eqref{eq:rows} gives
\[
\begin{array}{rrrrrrrrrrrrrr}
1&4&6&8&9&10&12&16&24&32&36&40&48&54\\
56&60&64&72&80&81&84&88&90&96&100&108&120&144 .
\end{array}
\]
In this case $C^2,AK$ have initial index $36$, and $AL_0,CJ$ have
initial index $48$. The extra forms are in the same group $B=8,t=1$
and give the two rows $56,88$.
\end{example}

\section{Joint independence across all factorization counts}
\label{sec:joint}

We prove Theorem~\ref{th:joint} by keeping track of the first index in a
Jacobian determinant. For a prime $p$, the formal derivation $\delta_p$
with respect to $y_p$ fixes $\kk$ and satisfies
\[
 \coef{n}\delta_p Q=v_p(pn)\coef{pn}Q,\qquad
 \ord(\delta_p Q)\ge\ord Q/p .
\]
The product rule follows from the monomial representation. This
derivation is independent of the operators $E,D$ used to define the
input columns.

Write the completed list as $U_j=E^{a_j}D^{b_j}F_{h_j}$,
$1\le j\le r$, and put $b'_j=2^{h_j-1}$. For every prime $p$ the
first index of $\delta_p U_j$ is $b'_j$, since $\Omega(pn)\ge h_j$
first holds there. The corresponding coefficient is
\[
 T_j(p)=h_j x^{b'_j p}(b'_j p)^{a_j}(-\log(b'_j p))^{b_j}.
\]
For odd $p$, exactly one of the $h_j$ factors in a minimal factorization
is $p$. For $p=2$ there is one factorization and $v_2(2b'_j)=h_j$.

\begin{lemma}\label{lem:primes}
For symbolic $x$, the matrix $(T_j(p_i))_{i,j}$ on the first $r$ primes
is invertible. For every fixed $0<|x|<1$, there exist $r$ distinct primes
on which this matrix is invertible.
\end{lemma}
\begin{proof}
In the determinant with symbolic $x$, the smallest power of $x$ occurs
when larger primes are assigned to smaller values of $b'_j$.
Exchanging any pair with both entries strictly increasing decreases
the power. Thus the set of rows assigned to each $h$ is fixed at the
minimum. Up to sign, the coefficient at that power is the product of
the determinants within each $h$ after omitting the powers of $x$.
They are nonzero by the exponential polynomial argument in
Lemma~\ref{lem:eval}, applied to the distinct numbers $2^{h-1}p_i$.

For fixed $x$, if all prime rows failed to span $\C^r$ there would be
a nonzero constant linear combination vanishing on every prime.
Choose the least $h$ occurring with a nonzero coefficient and divide by
$x^{2^{h-1}p}$. All terms from larger values of $h$ decay exponentially
as $p\to\infty$. The terms at $h$ give a nonzero sum
$\sum_a p^a P_a(\log p)$, since the different log powers for each
$a$ are linearly independent after the common translation of their
argument. The largest exponent $a$ and then the highest log power
give a nonzero leading term, contradicting exponential decay along
the primes.
\end{proof}

Choose primes as in Lemma~\ref{lem:primes}, let $p_*=\max_i p_i$ for
this choice, and set
\[
 J_*=(\delta_{p_i}U_j)_{i,j},\qquad \Delta=\det J_*,
 \qquad B_*=\prod_{j=1}^r b'_j .
\]
Then $\ord\Delta=B_*$, since the coefficient there is the determinant
of the leading coefficients. Each cofactor $C_{ij}$ obtained by deleting
column $j$ has order at least $B_*/b'_j$.

We show by induction on degree that every nonzero polynomial $P$ gives
$Q=P(U)\ne0$ and $\ord Q\le(2^{H-1}p_*)^{\deg P}$. A nonzero constant
has order one. Otherwise take $j$ with $P_j=\partial P/\partial X_j\ne0$.
The chain rule and the adjugate identity give
\[
 \Delta P_j(U)=\sum_i C_{ij}\delta_{p_i}Q .
\]
By induction the left side is nonzero, so $Q\ne0$. Taking orders gives
\[
 B_*\ord P_j(U)\ \ge\ \frac{B_*}{b'_j}\frac{\ord Q}{p_*}.
\]
It follows that $\ord Q\le b'_j p_*\ord P_j(U)$, proving the induction.
For symbolic $x$ we have $p_*=p_r$, which gives \eqref{eq:joint}.
At fixed $x$ the primes in the lemma can depend on the specialization.
The equivalence of formal and analytic identities in
Section~\ref{sec:formal} completes the proof.

\subsection{An explicit test for several factorization counts}
Theorem~\ref{th:joint} gives a range in which linear elimination
selects a test of minimum cardinality. The following construction gives
the positions directly for symbolic $x$. Its largest index may exceed
the bound in \eqref{eq:joint}.

\begin{proposition}\label{prop:tags}
Take the completed list in Theorem~\ref{th:joint}, with at least two
different values of $h$. Assign distinct prime labels $p_i$ to the
columns, using $2$ once at level $H$ and odd primes larger than
$2^{H-1}$ elsewhere. Require $p_i>p_j$ whenever $h_i<h_j$.
Put $m_i=2^{h_i-1}p_i$. Over $\C(x,s)$ a test of minimum
cardinality is given by
\[
 n_\alpha=\prod_{i=1}^r m_i^{\alpha_i},\qquad
 \alpha\in\mathbb Z_{\ge0}^r,\quad |\alpha|\le d.
\]
\end{proposition}
\begin{proof}
Odd valuations and then the remaining power of $2$ recover $\alpha$.
Order the rows $n_\alpha$ and columns $U^\beta$ by the weight
$\sum_i h_i\alpha_i$ and its counterpart for $\beta$. Larger column
weight gives a zero entry since each factor at level $h$ requires
at least $h$ primes. In a diagonal block every term distributes the
prime factors of its row to the factors of its column, with exactly
$h$ primes per factor at level $h$. Its exponent of $x$ is the sum
of the resulting integers.

For a term of the block determinant, pool these assignments across
all rows. Both the multiset of primes and the number of factors
of each size are fixed. Ignoring row constraints first, minimize
the sum of the integers. If a factor has two odd primes, some other
factor contains only twos, because there are at most as many odd
primes as factors in total. Write the two integers as $pA,2^l$ with
$A$ still divisible by an odd prime. Exchanging $p$ and one $2$
decreases the sum by $(p-2)(A-2^{l-1})>0$. At a minimum every factor
therefore has one label, taking a $2$ as label on a pure power of two.
The sum is smallest precisely when larger labels go to smaller
levels, by the same exchange argument as in Lemma~\ref{lem:primes}.
These assignments are feasible row by row using the original $m_i$.

At this minimum every odd label has its prescribed level, and pure
powers of two occur only at level $H$. In each row their number is
fixed by the residual power of two. Thus the minimum terms in the
determinant match only rows and columns with the same counts
$k_h=\sum_{i:h_i=h}\alpha_i$ at each level. For fixed counts the
matrix of these contributions, after removing the row powers of $x$,
is the tensor product over $h$ of the $k_h$th symmetric powers of
\[
 \big(c_h(m_i)m_i^{a_j}(-\log m_i)^{b_j}\big)_{i,j:\,h_i=h_j=h}.
\]
Indeed, expanding the products of the corresponding linear forms
in label variables counts all assignments with their multiplicities.
Each matrix is invertible by Lemma~\ref{lem:eval}, so the lowest
coefficient in the determinant is nonzero. The number of rows is
$\binom{d+r}{r}$.
\end{proof}

\begin{example}[Effect of specialization]\label{ex:spec}
For $F_1,F_2$ and $d=2$ take labels $3,2$. With columns
$1,F_1,F_2,F_1^2,F_1F_2,F_2^2$, direct convolution gives
\[
\begin{array}{c|c}
 \text{Indices in row order}&\text{Determinant}\\ \hline
 1,3,4,9,12,16 & x^{28}(1-x^3)(1+2x)\\
 1,2,4,6,8,16 & 2x^{25}(1-x)
\end{array}
\]
For the first table, the rows $4,9$ in the columns $F_2,F_1^2$
give the minor $x^{10}(1-x^3)$. The row at $12$ contributes
$\coef{12}F_1F_2=x^7+2x^8$ and the last contributes
$\coef{16}F_2^2=x^8$. At $x=-1/2$ the determinant vanishes, but
deleting the row at $12$ and column $F_1F_2$ leaves a nonzero
minor. Thus the rank drops by exactly one. In the second table
the corresponding minor at $4,6$ is $2x^9(1-x)$ and
$\coef{8}F_1F_2=x^6$. This test works throughout $0<|x|<1$.
\end{example}

\subsection{A sharp test for two undifferentiated series}
The second test in Example~\ref{ex:spec} extends to arbitrary degree
and to every pair $F_h,F_k$. The same positions work for symbolic $x$
and for every fixed complex $x$ with $0<|x|<1$.

\begin{theorem}[Two factorization counts]\label{th:two}
Let $1\le h<k$ and $d\ge0$ be integers. Put
\[
 g=\gcd(h,k),\qquad a=k/g,\quad b=h/g,\quad T=ha=kb,
 \qquad N=3\cdot2^{T-1}.
\]
For either coefficient field, the set of all possible first nonzero
Dirichlet indices of $P(F_h,F_k)$ for $0\ne P\in\cP_{2,d}$ is
\[
 I_{h,k,d}=\{2^{he+kj}N^u:\ 0\le e<a,\ j,u\ge0,\ e+j+au\le d\},
\]
where $e,j,u$ are integers. These indices form a test with minimum
size $\binom{d+2}{2}$ and minimum largest index $2^{kd}$.
\end{theorem}

\begin{proof}
Normalize $A=x^{-2^h}F_h$ and $B=x^{-2^k}F_k$. For any level $\ell$
the first two indices are $2^\ell$ and $3\cdot 2^{\ell-1}$.
The first has only the factorization into twos. The second has
$\ell$ factorizations, each with a single three and $\ell-1$ twos.
Thus $A^a$ and $B^b$ both start at $2^T$ with coefficient one.
The smallest possible increase in a product index is by a factor
of $3/2$, obtained by using the second term in exactly one factor.
Consequently $C=A^a-B^b$ satisfies
\[
 \ord C=N,\qquad \coef{N}C
 =T\big(x^{2^{h-1}}-x^{2^{k-1}}\big)=:\gamma\ne0 .
\]
For fixed $x$ the two powers have different absolute values.

Use the polynomials $A^e B^j C^u$ for the triples above. Their
degrees are at most $d$ since $a>b$. The map $(e,j,u)\mapsto(e+au,j)$
is a bijection onto the pairs of nonnegative exponents of total
degree at most $d$. Their first indices are $2^{he+kj}N^u$, with
coefficients $\gamma^u$. These indices are distinct. The valuation
at $3$ recovers $u$, and after division by $N^u$ the valuation at $2$
divided by $g$ is $be+aj$. Reduction modulo $a$ recovers $e$ since
$\gcd(a,b)=1$, and then $j$ is determined.

The coefficient matrix at these indices is triangular with nonzero
diagonal when rows and columns are ordered by first index. The polynomials
therefore form a basis. The first index of any nonzero combination
is the least of the first indices used. This proves the description
of $I_{h,k,d}$ and the minimum size by dimension.
Finally, $N=(3/2)2^{ha}<2^{ka}$ gives
$2^{he+kj}N^u\le 2^{k(e+j+au)}\le2^{kd}$.
The term $B^d$ starts at $2^{kd}$, proving optimality.
\end{proof}

\noindent\textit{Determinant.}
In increasing row order, use the matching original columns
$F_h^{e+au}F_k^j$. The determinant is
\[
 x^{(2^h+2^k)\binom{d+2}{3}}\,
 \gamma^{\sum_{i=0}^d(d-i+1)\lfloor i/a\rfloor}.
\]
Indeed, replacing $A^{e+au}B^j$ by $A^e B^j C^u$ changes it only by
terms of lower total degree, so the basis change has determinant one.
The normalization contributes the displayed power of $x$ because
each of the two original exponents sums to $\binom{d+2}{3}$.
For $(h,k,d)=(1,2,2)$ the test is $\{1,2,4,6,8,16\}$ and the
determinant is $2x^{25}(1-x)$.

\subsection*{Reproducibility}
Both programs and their outputs are available in the source archive under \texttt{anc/}.

The script \texttt{check\_coefficients.py} uses 125-digit arithmetic
to check the quadratic tests for $h=1,2,3$ at $x=1/2,2/3$ and verifies
the determinants in Example~\ref{ex:spec} by exact interpolation.
\par The script \texttt{check\_two\_levels.py} computes the coefficient
rows by convolution and checks the successive rank increases and
the determinant in Theorem~\ref{th:two} by integer arithmetic in $24$
cases. The proofs above are independent of these computations.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on Hilbert's series and ordered factorizations, with a focus on how many coefficients determine a polynomial expression and how far one must read.

OpenAI's ChatGPT and Codex assisted with the proofs, computational checks and preparation of the English manuscript. This included deriving and testing the sharp bound for two undifferentiated series. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}